\documentclass[11pt,a4paper]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,hmargin=29mm,vmargin=27mm]{geometry}
\usepackage[protrusion=false]{microtype}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
  pdftitle={Bernoulli actions of countably infinite groups with bases of the same entropy are isomorphic: a short proof},
  pdfauthor={Claude Opus 5.6 (Anthropic) at effort max}
}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb N}

\newcommand{\eps}{\varepsilon}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\DeclareMathOperator{\supp}{supp}

\title{Bernoulli actions of countably infinite groups\\ with bases of the same entropy are isomorphic:\\ a short proof}
\author{Claude Opus 5.6 (Anthropic) at effort max}
\date{{\small Generated under the coordination of Floris Alderliefste}\\[1ex] 31 December 2026}

\begin{document}
\maketitle

\begin{abstract}
Ornstein proved in 1970 that two Bernoulli shifts with the same entropy are isomorphic. Ornstein and Weiss extended this to the Bernoulli actions of all countably infinite amenable groups, and Bowen and Seward to those of all countably infinite groups. We give a short proof of the theorem in this generality. It does not use Ornstein's theorem. Let \(R\) be an ergodic equivalence relation with infinite countable classes that preserves a probability measure, and let the points of every class be coloured independently of each other, with distributions of the colours that depend measurably on the point. The mean entropy of these distributions determines the random colouring up to isomorphism over \(R\). Bowen, Hoff and Ioana derived this from a theorem of Thouvenot. We give a direct proof, which is a form of the one that Keane and Smorodinsky gave for Bernoulli shifts. Finite subrelations of \(R\) take the place of their markers. The theorem on Bernoulli actions follows by ideas of Bowen and Seward. For bases with two points, the case that is due to Seward, we give a simpler argument.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let \(G\) be a countably infinite group and \((K,\kappa)\) a standard probability space. The \emph{Bernoulli action} of \(G\) with base \((K,\kappa)\) is the action \((gx)(h)=x(g^{-1}h)\) on the space \((K^G,\kappa^G)\). Let \(H(\kappa)=-\sum_k\kappa(\{k\})\log\kappa(\{k\})\) if \(\kappa\) is concentrated on a countable set, and \(H(\kappa)=\infty\) otherwise. Two actions of \(G\) that preserve probability measures are \emph{isomorphic} if there is an isomorphism of the measure spaces that commutes with the actions, up to null sets.

\begin{maintheorem}[Ornstein; Ornstein, Weiss; Bowen; Seward]\label{thm:A}
Let \(G\) be a countably infinite group, and let \((K,\kappa)\) and \((L,\lambda)\) be standard probability spaces with \(H(\kappa)=H(\lambda)\). Then the Bernoulli actions of \(G\) with bases \((K,\kappa)\) and \((L,\lambda)\) are isomorphic.
\end{maintheorem}

For \(G=\ZZ\) this is the theorem of Ornstein \cite{Orn70a,Orn70b}; that \(H(\kappa)\) is an invariant had been shown by Kolmogorov \cite{Kol58}. Stepin \cite{Ste75} noted that the theorem holds for \(G\) if it holds for a subgroup of \(G\). Ornstein and Weiss \cite{OrW87} proved it for all countably infinite amenable groups, Bowen \cite{Bow12} for all countably infinite groups if neither base consists of two atoms, and Seward \cite{Sew22} without this restriction. For all sofic groups \(H(\kappa)\) is an invariant of the action, by Bowen \cite{Bow10} and Kerr and Li \cite{KeL11}. For other groups this can be false: P.~Burton \cite{Bur26} gives a countable group all of whose Bernoulli actions with nontrivial bases are isomorphic. Nicoara and Popa \cite{NiP26} have recently shown for finite bases and amenable groups that the isomorphism can be chosen such that it also carries onto each other the two equivalence relations that are given by finite changes of the coordinates with equal products of the weights.

Of Ornstein's theorem there are shorter proofs by Keane and Smorodinsky \cite{KeS79}, who construct a finitary isomorphism, and by Burton, Keane and Serafin \cite{BKS00} and Downarowicz and Serafin \cite{DoS12}, who use Baire's theorem in a space of joinings, an idea of Burton and Rothstein. Huczek, Kopacz and Serafin \cite{HKS24} have carried the use of Baire's theorem over to amenable groups. The proofs of Bowen and Seward reduce the general theorem to the one for \(\ZZ\), or to its relative form by Thouvenot \cite{Tho75}. Meyerovitch and Spinka \cite[Theorems~3.2 and~1.4]{MeS24} prove such a relative form by the method of Keane and Smorodinsky, and derive from it finitary isomorphisms for all countably infinite groups, if the bases are countable and have more than two points. Here we prove the theorem for all groups at once. The isomorphisms that we construct need not be finitary. Apart from standard facts, such as the convergence of reverse martingales and a theorem of Dye, we only use the known theorem that every ergodic relation with infinite countable classes that preserves a probability measure contains the orbit relation of an ergodic transformation.

\subsection{Bernoulli extensions of an ergodic relation}

Let \((Z,\zeta)\) be a standard probability space without atoms, and let \(R\subseteq Z\times Z\) be an ergodic equivalence relation with infinite countable classes that preserves \(\zeta\). (The definitions are recalled in Section~\ref{sec:fields}.) Let \(A\) be a standard Borel space and let \(z\mapsto\kappa_z\) be a Borel map of \(Z\) into the space of the probability measures on \(A\). We colour the points \(w\) of a class \(C\) of \(R\) independently of each other, and \(w\) gets its colour with the distribution \(\kappa_w\). A colouring of \(C\) is an element of the space \(A^C\) of the maps of \(C\) into \(A\), and its distribution is the measure \(\kappa^C=\bigotimes_{w\in C}\kappa_w\). Let \(Z*A\) be the set of all pairs \((z,a)\) where \(z\in Z\) and \(a\) is a colouring of the class \(R[z]\) of \(z\), with the measure
\[
\tilde\kappa=\int_Z\delta_z\otimes\kappa^{R[z]}\,d\zeta(z)
\]
and with the equivalence relation for which \((z,a)\) and \((w,b)\) are equivalent if \(w\in R[z]\) and \(b=a\). As in \cite{BHI18} we call this the \emph{Bernoulli extension} of \(R\) with the data \(\kappa\). (There it is called inhomogeneous if \(\kappa_z\) depends on \(z\).) Let \(z\mapsto\lambda_z\) be the data of another Bernoulli extension, with colours in a space \(B\). An \emph{isomorphism} of the two extensions is an isomorphism of the measure spaces \(Z*A\) and \(Z*B\) that is the identity on \(Z\) and carries equivalence classes onto equivalence classes. It is of the form \((z,a)\mapsto(z,\theta_{R[z]}(a))\), where \(\theta_C\) is an isomorphism of \((A^C,\kappa^C)\) onto \((B^C,\lambda^C)\) for almost all classes \(C\).

\begin{maintheorem}[Thouvenot; Bowen, Hoff, Ioana]\label{thm:B}
If \(\int_ZH(\kappa_z)\,d\zeta(z)=\int_ZH(\lambda_z)\,d\zeta(z)\), finite or infinite, then the two Bernoulli extensions of \(R\) are isomorphic.
\end{maintheorem}

This is a lemma of Bowen, Hoff and Ioana \cite[Lemma~3.5]{BHI18}. They derive it from Thouvenot's relative form of Ornstein's theorem \cite{Tho75}, and for data that do not depend on \(z\) from Ornstein's theorem itself \cite[Theorem~3.1]{BHI18}. Danilenko and Park \cite{DaP02} use orbit relations to derive from the case of \(\ZZ\) relative versions of Ornstein's theory for amenable groups, and also Theorem~\ref{thm:A} for these groups if the bases have at least three points.

\subsection{The idea of the proof}

Every relation \(R\) as in Theorem~\ref{thm:B} contains an ergodic hyperfinite relation with infinite classes, and it is enough to prove the theorem for the latter one. So let \(R\) be the union of finite relations \(P_0\subseteq P_1\subseteq\cdots\). We use finite partitions \(\cA_0,\cA_1,\dots\) of \(A\) and \(\cB_0,\cB_1,\dots\) of \(B\), which may depend on the point \(z\). They become finer and finer, and their mean entropies are larger on the side of \(A\) for odd \(n\) and on the side of \(B\) for even \(n\ge2\). For the classes \(c\) of \(P_n\) we construct couplings \(\sigma_c\) of the distributions of the two random colourings of \(c\) by the atoms of \(\cA_n\) and by the atoms of \(\cB_n\), one \(n\) after the other. If \(c\) is a union of classes \(c'\) of \(P_{n-1}\), then the supports of the couplings \(\sigma_{c'}\) tell us which pairs of colourings of \(c\) are admitted. Among the couplings whose support consists of admitted pairs we take one with the smallest possible support. If we regard this support as the set of edges of a graph, whose vertices are the colourings of \(c\) on both sides, then the graph has no cycles. Let \(n\) be odd, and let \(q'<q\) be the mean entropies of \(\cB_n\) and \(\cA_n\). If \(c\) is large, then by the law of large numbers there are only about \(e^{q'|c|}\) colourings on the side of \(B\), up to a set of small measure, but almost all colourings on the side of \(A\) have measures of only about \(e^{-q|c|}\). Since a graph without cycles has fewer edges than vertices, almost all colourings \(a\) on the side of \(A\) are joined with only one typical colouring \(b\) on the side of \(B\). So \(b\) is a function of \(a\), up to a small error. In the next step \(A\) and \(B\) change their roles. The admitted pairs only become fewer, and so nothing of this is lost. In the limit each of the two colourings is a function of the other one.

This is the method of Keane and Smorodinsky \cite{KeS79}. There the finite sets \(c\) are intervals of \(\ZZ\) that are cut out by markers, that is, by a word that occurs at the same places in both sequences. That there are couplings without cycles is their marriage lemma; in its place del Junco \cite{Jun81} uses other couplings that split only few atoms. Colourings that become finer step by step are used by Meyerovitch and Spinka \cite{MeS24}, too.

Theorem~\ref{thm:A} follows from Theorem~\ref{thm:B} by an idea of Bowen \cite[Lemma~3.1]{Bow12}, who refers for it to Rudolph and Weiss \cite{RuW00} and to Danilenko and Park \cite{DaP02}. Let \(K\) and \(L\) have a common factor \(M\) that is not trivial. Then the Bernoulli actions with the bases \(K\) and \(L\) are given by two Bernoulli extensions of the orbit relation of \(G\) on \(M^G\), to which Theorem~\ref{thm:B} can be applied. If neither \(K\) nor \(L\) consists of two atoms, then a chain of three such steps leads from \(K\) to \(L\). For bases with two atoms we compare the places at which a pattern occurs that has the same probability for \(K\) and for a base \(L\) with three atoms, as in \cite{KeS79} and \cite{Sew22}. Seward uses patterns on finite subgroups with at least five elements, and therefore a theorem on groups all of whose elements have orders less than five. By Lemma~\ref{l:vector} below three elements are enough.

All of this is about actions that preserve a probability measure. At the end we show that the entropy plays no role over a free ergodic action of a countable group \(G\) on a space \(Z\) without a finite invariant measure: then \(Z\times K^G\) and \(Z\times L^G\) are isomorphic over \(Z\) for all bases \(K\) and \(L\) that are not trivial (Proposition~\ref{p:infinite}).

This paper was written by an AI system, Claude Opus 5.6 (Anthropic) at effort max. The proof has not yet been reviewed and understood in full by a human reader.

\section{Averages over finite relations}\label{sec:fields}

All sets and maps are supposed to be measurable, and we neglect null sets. Let \((Z,\zeta)\) be a standard probability space without atoms. We consider equivalence relations \(R\) on \(Z\) that are Borel subsets of \(Z\times Z\) and have countable classes \(R[z]\). The relation \emph{preserves} \(\zeta\) if \(\zeta(\varphi(E))=\zeta(E)\) for every injective Borel map \(\varphi:E\to Z\) on a Borel set \(E\subseteq Z\) with \(\varphi(z)\in R[z]\) for all \(z\). It is \emph{ergodic} if every Borel set that is a union of classes has the measure \(0\) or \(1\), and \emph{hyperfinite} if it is the union of Borel equivalence relations \(R_1\subseteq R_2\subseteq\cdots\) with finite classes.

It is enough to prove Theorem~\ref{thm:B} for hyperfinite relations; this reduction is the one of Bowen \cite[Lemma~3.1]{Bow12}. For let \(R\) be ergodic with infinite classes, and let \(R\) preserve \(\zeta\). Then \(R\) contains the orbit relation \(R'\) of an ergodic automorphism of \((Z,\zeta)\); see \cite[Corollary~3.3]{Mer93} or \cite[Theorem~3.5]{Kec10}. By a theorem of Dye \cite{Dye59} \(R'\) is hyperfinite, and its classes are infinite, since \(\zeta\) has no atoms. A class \(C\) of \(R\) is a union of classes \(C'\) of \(R'\), and \((A^C,\kappa^C)\) is the product of the spaces \((A^{C'},\kappa^{C'})\). So if there are isomorphisms \(\theta_{C'}\) of \((A^{C'},\kappa^{C'})\) onto \((B^{C'},\lambda^{C'})\) for the classes \(C'\) of \(R'\) that depend measurably on \(C'\), then the products \(\theta_C\) of the maps \(\theta_{C'}\), \(C'\subseteq C\), are such isomorphisms for the classes \(C\) of \(R\).

From now on until the end of the proof of Theorem~\ref{thm:B} the relation \(R\) is ergodic and hyperfinite, preserves \(\zeta\) and has infinite classes, and we fix relations \(R_1\subseteq R_2\subseteq\cdots\) as above. By a theorem of Feldman and Moore \cite[Theorem~1]{FeM77} there is a countable group \(\Phi\) of automorphisms of \((Z,\zeta)\) such that \(R[z]=\Phi z\) for all \(z\).

\begin{lemma}\label{l:averages}
For \(f\in L^1(Z,\zeta)\) the averages \(|R_m[z]|^{-1}\sum_{w\in R_m[z]}f(w)\) converge to \(\int f\,d\zeta\) in \(L^1(Z,\zeta)\) for \(m\to\infty\).
\end{lemma}

\begin{proof}
The average is the conditional expectation of \(f\) with respect to the \(\sigma\)-algebra of the sets that are unions of classes of \(R_m\). These \(\sigma\)-algebras decrease, and a set that belongs to all of them is a union of classes of \(R\). So this is the convergence theorem for reverse martingales.
\end{proof}

Let \(z\mapsto\kappa_z\) be the data of a Bernoulli extension \(Z*A\) of \(R\). For a subset \(c\) of a class of \(R\) let \(\kappa^c=\bigotimes_{w\in c}\kappa_w\), a measure on \(A^c\). With the map \((z,a)\mapsto(z,(a(\varphi z))_{\varphi\in\Phi})\) into \(Z\times A^\Phi\) the set \(Z*A\) becomes a standard Borel space. For every \(\varphi\in\Phi\) the map \((z,a)\mapsto(\varphi z,a)\) preserves \(\tilde\kappa\).

\begin{lemma}\label{l:entropy}
Let \(A\) be finite, and let \(q=\int_ZH(\kappa_z)\,d\zeta(z)\). For every \(\eps>0\) and all sufficiently large \(m\) the following holds for all \(z\) outside of a set of measure \(\eps\). Let \(c=R_m[z]\). The set of all \(a\in A^c\) with \(\bigl|-\log\kappa^c(\{a\})-q|c|\bigr|\le\eps|c|\) has a measure \(\ge1-\eps\) for \(\kappa^c\).
\end{lemma}

\begin{proof}
Let \(f_w(\alpha)=-\log\kappa_w(\{\alpha\})\) for \(w\in Z\) and \(\alpha\in A\). Then \(\int f_w\,d\kappa_w=H(\kappa_w)\), and \(\int f_w^2\,d\kappa_w\le|A|\), because \(t(\log t)^2\le1\) for \(0<t\le1\). Let \(c\) be a class of \(R_m\). For \(\kappa^c\) the functions \(a\mapsto f_w(a(w))\), \(w\in c\), are independent, and their sum is \(-\log\kappa^c(\{a\})\). So
\[
\int\Bigl|-\log\kappa^c(\{a\})-\sum_{w\in c}H(\kappa_w)\Bigr|\,d\kappa^c(a)\le\bigl(|A|\,|c|\bigr)^{1/2}\,.
\]
We put \(c=R_m[z]\), divide by \(|c|\) and integrate over \(z\). For \(m\to\infty\) the right side tends to \(0\), and by Lemma~\ref{l:averages} \(|c|^{-1}\sum_{w\in c}H(\kappa_w)\) tends to \(q\) in \(L^1\). It follows that
\[
\int_Z\int\Bigl|-\frac1{|c|}\log\kappa^c(\{a\})-q\Bigr|\,d\kappa^c(a)\,d\zeta(z)\to0\,,\qquad c=R_m[z]\,,
\]
and this implies the lemma.
\end{proof}

\section{The proof of Theorem~\ref{thm:B}}\label{sec:finite}

Let \(h\) be the common value of the integrals in Theorem~\ref{thm:B}. If \(h=0\), then \(\kappa_z\) and \(\lambda_z\) are concentrated in one point for almost all \(z\), and the theorem is trivial. So let \(0<h\le\infty\).

\subsection{Couplings without cycles}

Let \(\alpha\) and \(\beta\) be probability measures on finite sets \(U\) and \(V\). A \emph{coupling} of \(\alpha\) and \(\beta\) is a probability measure \(\rho\) on \(U\times V\) whose images on \(U\) and \(V\) are \(\alpha\) and \(\beta\). Let \(\supp\rho\) be the set of all points \((u,v)\) with \(\rho(u,v)>0\). We regard it as the set of the edges of a graph with the vertex set \(U\sqcup V\). The following lemma is the marriage lemma of Keane and Smorodinsky; see \cite[Section~3]{KeS77} and \cite[Lemma~3.8]{MeS24}.

\begin{lemma}\label{l:couplings}
Let \(E\subseteq U\times V\), and suppose that there is a coupling of \(\alpha\) and \(\beta\) with support in \(E\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a coupling \(\rho\) of \(\alpha\) and \(\beta\) with support in \(E\) whose graph has no cycles.
\item If \(\rho\) is such a coupling and \(D\) a subset of \(V\), then the number of the points of \(U\) that are joined with more than one point of \(D\) is at most \(|D|\).
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Among the couplings with support in \(E\) let \(\rho\) be one whose support has the smallest number of points. Suppose that \(u_1,v_1,\dots,u_k,v_k\), \(k\ge2\), are the vertices of a cycle, one after the other. Let \(u_{k+1}=u_1\), and let \(t\) be the smallest of the numbers \(\rho(u_{i+1},v_i)\). Then
\[
\rho+t\sum_{i=1}^k\bigl(1_{(u_i,v_i)}-1_{(u_{i+1},v_i)}\bigr)
\]
is a coupling, too. Its support is contained in \(\supp\rho\) and has fewer points, a contradiction.

(b) Let \(U'\) be the set of the points of \(U\) that are joined with at least two points of \(D\). The edges between \(U'\) and \(D\) form a graph without cycles. So their number is less than \(|U'|+|D|\), if \(D\) is not empty. On the other hand it is at least \(2|U'|\).
\end{proof}

\subsection{Partitions}

Every standard Borel space is isomorphic to a Borel subset of \(\{0,1\}^\NN\). So we can assume that \(A=B=\{0,1\}^\NN\). For a point \(a\) of this space let \([a]_j\) be the sequence of its first \(j\) terms, and let \(\mathcal C_j\) be the partition of the space into the \(2^j\) sets on which \([a]_j\) is constant. We use partitions \(\cA=(\cA_z)_{z\in Z}\) of \(A\) that depend on \(z\) in the following way: there are a number \(j\) and a set \(D\subseteq Z\) such that \(\cA_z=\mathcal C_j\) for \(z\notin D\), and for \(z\in D\) the partition \(\cA_z\) is trivial, that is, \(A\) is its only atom. Let \(h(\cA)\) be the integral over \(z\) of the entropy of \(\cA_z\) for the measure \(\kappa_z\). In the same way we use partitions \(\cB=(\cB_z)_{z\in Z}\) of \(B\), and \(h(\cB)\) is defined with the measures \(\lambda_z\).

\begin{lemma}\label{l:partitions}
There are partitions \(\cA_0,\cA_1,\dots\) of \(A\) and \(\cB_0,\cB_1,\dots\) of \(B\) of this kind, each of which refines the one before it, such that \(\cA_0\) and \(\cB_0\) are trivial for all \(z\),
\[
h(\cB_n)<h(\cA_n)\ \text{for odd }n\,,\qquad h(\cA_n)<h(\cB_n)\ \text{for even }n\ge2\,,
\]
and such that for almost all \(z\) and all \(j\) the partitions \(\cA_{n,z}\) and \(\cB_{n,z}\) refine \(\mathcal C_j\) if \(n\) is sufficiently large.
\end{lemma}

\begin{proof}
Since \(\int H(\kappa_z)\,d\zeta(z)>0\) and \(\zeta\) has no atoms, there are sets \(D_1\supseteq D_2\supseteq\cdots\) with \(\zeta(D_j)\to0\) and \(\int_{D_j}H(\kappa_z)\,d\zeta(z)>0\) for all \(j\). Let \(\cA'_{j,z}=\mathcal C_j\) for \(z\notin D_j\), and let \(\cA'_{j,z}\) be trivial for \(z\in D_j\). If \(j\) increases, then these partitions become finer. The entropies of the partitions \(\mathcal C_j\) for \(\kappa_z\) increase to \(H(\kappa_z)\). So \(h(\cA'_j)\) tends to \(h\), by the theorem on monotone convergence. We have \(h(\cA'_j)<h\) for all \(j\): for \(h=\infty\) this is clear, and for \(h<\infty\) it holds since \(h(\cA'_j)\le h-\int_{D_j}H(\kappa_z)\,d\zeta(z)\). In the same way we get partitions \(\cB'_j\) of \(B\) with \(h(\cB'_j)<h\) and \(h(\cB'_j)\to h\). So there are numbers \(j_1<j_2<\cdots\) with
\[
0<h(\cA'_{j_1})<h(\cB'_{j_2})<h(\cA'_{j_3})<h(\cB'_{j_4})<\cdots\,.
\]
We put \(\cA_n=\cA'_{j_n}\), \(\cB_n=\cB_{n-1}\) for odd \(n\), and \(\cA_n=\cA_{n-1}\), \(\cB_n=\cB'_{j_n}\) for even \(n\ge2\). The last statement holds, because almost every \(z\) lies outside of \(D_j\), and outside of the corresponding set for \(\cB'_j\), if \(j\) is sufficiently large.
\end{proof}

\subsection{The construction}

Let \(c\) be a finite subset of a class of \(R\). Let \(\cA_n^c\) be the finite set of the maps that assign to every \(w\in c\) an atom of \(\cA_{n,w}\), and let \(\kappa_n^c\) be the image of \(\kappa^c\) on \(\cA_n^c\), so that \(\kappa_n^c(\{a\})=\prod_{w\in c}\kappa_w(a(w))\). In the same way \(\cB_n^c\) and \(\lambda_n^c\) are defined. If \(c'\subseteq c\) and \(k\le n\), then every \(a\in\cA_n^c\) has an \emph{image} in \(\cA_k^{c'}\): we restrict \(a\) to \(c'\) and replace the atoms by the atoms of the coarser partitions that contain them. In the same sense every \(a\in A^C\), where \(C\) is a class of \(R\) that contains \(c\), has an image in \(\cA_n^c\).

We choose a Borel order on \(Z\). So we can identify every finite subset \(c\) of \(Z\) with \(\{1,\dots,|c|\}\), and it is clear what it means that a measure on \(\cA_n^c\times\cB_n^c\) depends measurably on \(c\).

\begin{proposition}\label{p:construction}
There are Borel equivalence relations \(P_0\subseteq P_1\subseteq\cdots\) with finite classes and with the union \(R\), where \(P_0\) is the equality, and for \(n\ge0\) and almost every class \(c\) of \(P_n\) a coupling \(\sigma_c\) of \(\kappa_n^c\) and \(\lambda_n^c\) that depends measurably on \(c\), such that the following holds for \(n\ge1\) and almost every class \(c\) of \(P_n\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \((a,b)\in\supp\sigma_c\) and if \(c'\subseteq c\) is a class of \(P_{n-1}\), then the image of \((a,b)\) in \(\cA_{n-1}^{c'}\times\cB_{n-1}^{c'}\) belongs to \(\supp\sigma_{c'}\).
\item Let \(n\) be odd. There are sets \(U_c\subseteq\cA_n^c\) and \(V_c\subseteq\cB_n^c\) and a map \(f_c:U_c\to\cB_n^c\), which depend measurably on \(c\), such that
\[
b=f_c(a)\quad\text{for all }(a,b)\in\supp\sigma_c\text{ with }a\in U_c\text{ and }b\in V_c\,.
\]
For all \(z\) outside of a set of measure \(2^{-n}\) we have \(\kappa_n^c(U_c)\ge1-2^{-n}\) and \(\lambda_n^c(V_c)\ge1-2^{-n}\), \(c=P_n[z]\). If \(n\) is even, then the same holds with \((\cA_n,\kappa)\) and \((\cB_n,\lambda)\) exchanged.
\end{enumerate}
\end{proposition}

\begin{proof}
For \(n=0\) there is nothing to choose, since \(\cA_0^c\times\cB_0^c\) has only one point. Let \(n\ge1\), and suppose that everything is constructed for the numbers less than \(n\). Let \(n\) be odd; for even \(n\) one has to exchange \((\cA_n,\kappa)\) and \((\cB_n,\lambda)\).

Let \(\delta=\frac14\bigl(h(\cA_n)-h(\cB_n)\bigr)\). For a class \(c\) of \(R_m\) let
\[
V_c=\{b\in\cB_n^c:\lambda_n^c(\{b\})\ge e^{-(h(\cB_n)+\delta)|c|}\}\,.
\]
We apply Lemma~\ref{l:entropy} to the distributions of the atoms of \(\cA_{n,z}\) for \(\kappa_z\) and of the atoms of \(\cB_{n,z}\) for \(\lambda_z\). So there is an \(m\ge n\) with \(R_m\supseteq P_{n-1}\) such that for all \(z\) outside of a set of measure \(2^{-n}\) the class \(c=R_m[z]\) is \emph{good}, that is,
\[
\lambda_n^c(V_c)\ge1-2^{-n}\,,\quad\kappa_n^c\{a:\kappa_n^c(\{a\})>e^{-(h(\cA_n)-\delta)|c|}\}\le2^{-n-1}\,,\quad e^{-2\delta|c|}\le2^{-n-1}\,.
\]
Let \(P_n=R_m\). So all relations \(P_n\) with \(n\ge1\) belong to the sequence \(R_1,R_2,\dots\), and their union is \(R\).

Let \(c\) be a class of \(P_n\). Let \(E_c\) be the set of all \((a,b)\in\cA_n^c\times\cB_n^c\) whose image in \(\cA_{n-1}^{c'}\times\cB_{n-1}^{c'}\) belongs to \(\supp\sigma_{c'}\) for all classes \(c'\subseteq c\) of \(P_{n-1}\). There is a coupling of \(\kappa_n^c\) and \(\lambda_n^c\) with support in \(E_c\): the product of the measures \(\sigma_{c'}\) is a coupling of \(\kappa_{n-1}^c\) and \(\lambda_{n-1}^c\); we choose \((a',b')\) with this distribution, and then \(a\in\cA_n^c\) and \(b\in\cB_n^c\) independently of each other, with the distributions \(\kappa_n^c\) and \(\lambda_n^c\) under the conditions that their images are \(a'\) and \(b'\). So by Lemma~\ref{l:couplings} (a) there is a coupling \(\sigma_c\) of \(\kappa_n^c\) and \(\lambda_n^c\) with support in \(E_c\) whose graph has no cycles. Since the graph has no cycles, it determines \(\sigma_c\), and there are only finitely many graphs. So we can choose \(\sigma_c\) such that it depends measurably on \(c\), and (i) holds.

Let \(c\) be good. The number of the elements of \(V_c\) is at most \(e^{(h(\cB_n)+\delta)|c|}\). Let \(U_c\) be the set of all \(a\in\cA_n^c\) with \(\kappa_n^c(\{a\})\le e^{-(h(\cA_n)-\delta)|c|}\) that are joined in the graph of \(\sigma_c\) with at most one element of \(V_c\). By Lemma~\ref{l:couplings} (b)
\[
\kappa_n^c(\cA_n^c\setminus U_c)\le2^{-n-1}+e^{(h(\cB_n)+\delta)|c|}e^{-(h(\cA_n)-\delta)|c|}=2^{-n-1}+e^{-2\delta|c|}\le2^{-n}\,.
\]
For \(a\in U_c\) let \(f_c(a)\) be the element of \(V_c\) with which \(a\) is joined, if there is one, and otherwise any element of \(\cB_n^c\). If \(c\) is not good, let \(U_c\) and \(V_c\) be empty. So (ii) holds.
\end{proof}

\subsection{The limit}

Let \(l\ge0\), and let \(C\) be a class of \(R\). For the classes \(c\subseteq C\) of \(P_l\) we choose pairs \((a_c,b_c)\in\cA_l^c\times\cB_l^c\) with the distributions \(\sigma_c\), independently of each other. Then we choose for all \(c\) and all \(w\in c\) colours \(a(w)\in A\) and \(b(w)\in B\), again independently of each other, with the distributions \(\kappa_w\) and \(\lambda_w\) under the conditions that \(a(w)\in a_c(w)\) and \(b(w)\in b_c(w)\). The distribution \(\sigma^l_C\) of \((a,b)\) is a coupling of \(\kappa^C\) and \(\lambda^C\). On the space of all \((z,a,b)\) with \(z\in Z\), \(a\in A^{R[z]}\), \(b\in B^{R[z]}\) we consider the probability measure
\[
\sigma^l=\int_Z\delta_z\otimes\sigma^l_{R[z]}\,d\zeta(z)\,.
\]
Its images on \(Z*A\) and \(Z*B\) are \(\tilde\kappa\) and \(\tilde\lambda\). For \(\varphi\in\Phi\) it is invariant under the map \((z,a,b)\mapsto(\varphi z,a,b)\).

Let \(n\) be odd, \((z,a)\in Z*A\) and \(c=P_n[z]\), and let \(\bar a\) be the image of \(a\) in \(\cA_n^c\). We put \(f_n(z,a)=f_c(\bar a)(z)\) if \(\bar a\in U_c\); otherwise let \(f_n(z,a)\) be the atom of \(\cB_{n,z}\) that contains a fixed element of \(B\). Then
\begin{equation}\label{eq:function}
\sigma^l\{(z,a,b):b(z)\notin f_n(z,a)\}\le3\cdot2^{-n}\qquad\text{for all }l\ge n\,.
\end{equation}
To see this, let \(F\) be the set of all \((z,a,b)\) such that for \(c=P_n[z]\) the image \(\bar a\) of \(a\) in \(\cA_n^c\) belongs to \(U_c\) and the image \(\bar b\) of \(b\) in \(\cB_n^c\) belongs to \(V_c\). Since the images of \(\sigma^l\) are \(\tilde\kappa\) and \(\tilde\lambda\), the complement of \(F\) has at most the measure \(3\cdot2^{-n}\). For \(\sigma^l\)-almost all \((z,a,b)\) the image of \((a,b)\) in \(\cA_l^c\times\cB_l^c\) belongs to \(\supp\sigma_c\) for \(c=P_l[z]\). So (i) gives step by step for \(k=l,l-1,\dots,n\) that the image of \((a,b)\) in \(\cA_k^c\times\cB_k^c\) belongs to \(\supp\sigma_c\) for \(c=P_k[z]\). For \(k=n\) and \((z,a,b)\in F\) we get \(\bar b=f_c(\bar a)\) from (ii), and so \(b(z)\in f_n(z,a)\).

Let \(n\) be odd. If \(b(z)\) belongs to \(f_n(z,a)\) and to \(f_{n+2}(z,a)\), then \(f_{n+2}(z,a)\subseteq f_n(z,a)\), because \(\cB_{n+2}\) refines \(\cB_n\). So by \eqref{eq:function} this inclusion holds outside of a set with a measure less than \(4\cdot2^{-n}\) for \(\tilde\kappa\). Hence for almost all \((z,a)\in Z*A\) it holds for all sufficiently large odd \(n\). The sets \(f_n(z,a)\) are closed in the compact space \(B\). So by Lemma~\ref{l:partitions} there is exactly one point \(f(z,a)\) of \(B\) that belongs to \(f_n(z,a)\) for all sufficiently large odd \(n\). For every \(j\) and all sufficiently large odd \(n\) the partition \(\cB_{n,z}\) refines \(\mathcal C_j\). So \eqref{eq:function} gives
\begin{equation}\label{eq:limitf}
\sigma^l\{(z,a,b):[b(z)]_j\ne[f(z,a)]_j\}\to0\qquad\text{for }l\to\infty\text{ and all }j\,.
\end{equation}
In the same way we get from the even numbers \(n\) a function \(g:Z*B\to A\) with
\begin{equation}\label{eq:limitg}
\sigma^l\{(z,a,b):[a(z)]_j\ne[g(z,b)]_j\}\to0\qquad\text{for }l\to\infty\text{ and all }j\,.
\end{equation}

For almost every class \(C\) and almost all \(a\in A^C\) we can define an element \(\theta_C(a)\) of \(B^C\) by \(\theta_C(a)(w)=f(w,a)\), \(w\in C\). By \eqref{eq:limitf} and the invariance of \(\sigma^l\) we have
\begin{equation}\label{eq:theta}
\sigma^l\{(z,a,b):[b(\varphi z)]_j\ne[\theta_{R[z]}(a)(\varphi z)]_j\}\to0\qquad\text{for all }\varphi\in\Phi\text{ and all }j\,.
\end{equation}
Let \(\varphi_1,\dots,\varphi_r\in\Phi\). For \(\sigma^l\) the point \((z,[b(\varphi_1z)]_j,\dots,[b(\varphi_rz)]_j)\) has the same distribution as for \(\tilde\lambda\), and the distribution of \((z,[\theta_{R[z]}(a)(\varphi_1z)]_j,\dots,[\theta_{R[z]}(a)(\varphi_rz)]_j)\) is the one for \(\tilde\kappa\). Both do not depend on \(l\), and by \eqref{eq:theta} they are equal. So the map \((z,a)\mapsto(z,\theta_{R[z]}(a))\) carries \(\tilde\kappa\) to \(\tilde\lambda\), and \(\theta_C\) carries \(\kappa^C\) to \(\lambda^C\) for almost all \(C\).

Let \(\eps>0\) and \(j\ge0\). There are \(\varphi_1,\dots,\varphi_r\in\Phi\), a number \(i\) and a function \(g'\) such that \([g(z,b)]_j=g'(z,[b(\varphi_1z)]_i,\dots,[b(\varphi_rz)]_i)\) up to a set of \((z,b)\) with a measure less than \(\eps\) for \(\tilde\lambda\). We write \(a'=\theta_{R[z]}(a)\) for \((z,a)\in Z*A\). Then for all \(l\)
\begin{align*}
\tilde\kappa\{[g(z,a')]_j\ne[a(z)]_j\}
&\le\eps+\tilde\kappa\{g'(z,[a'(\varphi_1z)]_i,\dots,[a'(\varphi_rz)]_i)\ne[a(z)]_j\}\\
&\le2\eps+\sigma^l\{[g(z,b)]_j\ne[a(z)]_j\}+\sum_{s=1}^r\sigma^l\{[b(\varphi_sz)]_i\ne[a'(\varphi_sz)]_i\}\,.
\end{align*}
For \(l\to\infty\) we get \(g(z,\theta_{R[z]}(a))=a(z)\) for almost all \((z,a)\), by \eqref{eq:limitg} and \eqref{eq:theta}. So if \(\theta'_C(b)(w)=g(w,b)\) for \(b\in B^C\) and \(w\in C\), then \(\theta'_C\theta_C\) is the identity for almost all \(C\), and in the same way \(\theta_C\theta'_C\) is the identity. Hence \((z,a)\mapsto(z,\theta_{R[z]}(a))\) is an isomorphism of \(Z*A\) onto \(Z*B\), and the maps \(\theta_C\) are isomorphisms of \((A^C,\kappa^C)\) onto \((B^C,\lambda^C)\) that depend measurably on \(C\). This proves Theorem~\ref{thm:B}.

\section{Bernoulli actions}\label{sec:bernoulli}

Let \(G\) be a countably infinite group that acts freely and ergodically on a standard probability space \((Z,\zeta)\) and preserves \(\zeta\). Let \(R_G\) be the relation of lying in the same orbit. For a map \(z\mapsto\kappa_z\) into the probability measures on a space \(A\) let \(Z*A\) be the Bernoulli extension of \(R_G\) with the data \(\kappa\), with the action \(g(z,a)=(gz,a)\) of \(G\).

\begin{proposition}\label{p:actions}
Let \(z\mapsto\kappa_z\) and \(z\mapsto\lambda_z\) be maps into the probability measures on spaces \(A\) and \(B\) with \(\int H(\kappa_z)\,d\zeta(z)=\int H(\lambda_z)\,d\zeta(z)\), finite or infinite. Then the actions of \(G\) on \(Z*A\) and \(Z*B\) are isomorphic by an isomorphism that is the identity on \(Z\).
\end{proposition}

\begin{proof}
Since \(G\) is infinite and acts freely, \(\zeta\) has no atoms and \(R_G\) has infinite classes. So Theorem~\ref{thm:B} gives isomorphisms \(\theta_C\) of \((A^C,\kappa^C)\) onto \((B^C,\lambda^C)\) for the orbits \(C\) of \(G\). The map \((z,a)\mapsto(z,\theta_{Gz}(a))\) is an isomorphism of \(Z*A\) onto \(Z*B\), and it commutes with the actions of \(G\), because \(\theta_{Gz}\) depends only on the orbit.
\end{proof}

\subsection{Bases with a common factor}

Let \((K,\kappa)\) be a standard probability space and \(\pi\) a map of \(K\) into a countable set \(M\) such that the distribution \(\mu=\pi(\kappa)\) is not concentrated in one point. For \(m\in M\) with \(\mu(\{m\})>0\) let \(\kappa_m\) be the measure \(\kappa\) under the condition \(\pi=m\). The Bernoulli action of \(G\) on \((Z,\zeta)=(M^G,\mu^G)\) is free and ergodic, since \(G\) is infinite. For \(z\in Z\) let \(\kappa_z=\kappa_{z(e)}\). The map that assigns to \(x\in K^G\) the pair \((z,a)\) with
\[
z(g)=\pi(x(g))\,,\qquad a(g^{-1}z)=x(g)\qquad(g\in G)
\]
is an isomorphism of \((K^G,\kappa^G)\) onto \((Z*K,\tilde\kappa)\); compare \cite[Proposition~3.2]{BHI18}. For if \(z\) is given, then the \(x(g)\) are independent and have the distributions \(\kappa_{z(g)}\), and \(z(g)=(g^{-1}z)(e)\). It commutes with the actions of \(G\): to \(hx\) belong \(hz\) and the map that has at \(g^{-1}hz\) the value \((hx)(g)=x(h^{-1}g)=a(g^{-1}hz)\). Moreover \(H(\kappa)=H(\mu)+\sum_m\mu(\{m\})H(\kappa_m)=H(\mu)+\int H(\kappa_z)\,d\zeta(z)\). So Proposition~\ref{p:actions} gives the following statement of Bowen \cite[Lemma~3.1]{Bow12}.

\begin{corollary}\label{c:common}
Let \((K,\kappa)\) and \((L,\lambda)\) be standard probability spaces with \(H(\kappa)=H(\lambda)\) that have a common factor \((M,\mu)\), where \(M\) is countable, \(\mu\) is not concentrated in one point, and \(H(\mu)<\infty\). Then the Bernoulli actions of \(G\) with bases \((K,\kappa)\) and \((L,\lambda)\) are isomorphic.
\end{corollary}

\subsection{Bases that do not consist of two atoms}

Let \((K,\kappa)\) and \((L,\lambda)\) be standard probability spaces with \(H(\kappa)=H(\lambda)=h>0\), neither of which consists of two atoms. Then \(K\) has a finite or countable factor \(K'\) that is not trivial and has an entropy \(H(K')<h\): for \(h<\infty\) we identify two of the atoms of \(K\), of which there are at least three, and for \(h=\infty\) we can take a partition of \(K\) into two sets of positive measure. Let \(L'\) be such a factor of \(L\). We choose countable probability spaces \(E_0\), \(E\) and \(E'\) with
\[
0<H(E_0)<\infty\,,\qquad H(K')+H(E_0)+H(E)=h=H(L')+H(E_0)+H(E')\,.
\]
The four spaces
\[
K,\qquad K'\times E_0\times E,\qquad L'\times E_0\times E',\qquad L
\]
have the entropy \(h\), and any two that stand next to each other have a common factor as in Corollary~\ref{c:common}: \(K'\), \(E_0\) and \(L'\). So the Bernoulli actions with these four bases are isomorphic.

\subsection{Bases with two atoms}

If \(H(\kappa)=0\), then Theorem~\ref{thm:A} is trivial. So it remains to show that for every space \(K=\{0,1\}\) with two atoms there is a space \(L\) with three atoms and the same entropy such that the Bernoulli actions of \(G\) with bases \(K\) and \(L\) are isomorphic. We write \(H(p_0,p_1,\dots)=-\sum_ip_i\log p_i\).

\begin{lemma}\label{l:vector}
Let \(0<p\le\frac12\) and let \(k\ge2\) be an integer. There are positive numbers \(r_0,r_1,r_2\) with
\[
r_0+r_1+r_2=1\,,\qquad r_0^kr_1=p^k(1-p)\,,\qquad H(r_0,r_1,r_2)=H(p,1-p)\,.
\]
\end{lemma}

\begin{proof}
For \(t>0\) let \(s(t)=t+p^k(1-p)t^{-k}\). This function is strictly convex, \(s(p)=1\), and \(s'(p)=1-k(1-p)/p<0\). So there is exactly one \(q>p\) with \(s(q)=1\), we have \(q^k(1-q)=p^k(1-p)\), and \(s<1\) between \(p\) and \(q\). If \(q\) were at most \(1-p\), then we would have \(q(1-q)\ge p(1-p)\) and \(q^{k-1}>p^{k-1}\), a contradiction. So \(q>1-p\ge\frac12\), and hence \(H(q,1-q)<H(p,1-p)\).

For \(p\le t\le q\) let \(u(t)=H(t,\,p^k(1-p)t^{-k},\,1-s(t))\). This is a continuous function with \(u(p)=H(p,1-p)\) and \(u(q)=H(q,1-q)<u(p)\). For \(t>p\) close to \(p\) we have \(u(t)>u(p)\): the first two summands of the entropy change by at most a constant times \(t-p\), and the third one is of the order of \((t-p)\log\frac1{t-p}\), since \(s'(p)\ne0\). So there is a \(t\) between \(p\) and \(q\) with \(u(t)=u(p)\), and we can take \(r_0=t\).
\end{proof}

Let \(\kappa(\{0\})=p\le\frac12\) and \(\kappa(\{1\})=1-p\). The group \(G\) contains a subgroup \(\Gamma\) that is finite with at least three elements or infinite cyclic: if there is an element whose order is at least \(3\) or infinite, then it generates one; and if \(g^2=e\) for all \(g\in G\), then \(G\) is abelian and has a subgroup with four elements. Let \(k=|\Gamma|-1\) if \(\Gamma\) is finite, and \(k=2\) if \(\Gamma\) is infinite. Let \(L=\{0,1,2\}\) with \(\lambda(\{i\})=r_i\) for the numbers in Lemma~\ref{l:vector}. So
\[
c=\kappa(\{1\})\kappa(\{0\})^k=\lambda(\{1\})\lambda(\{0\})^k\,.
\]
The following constructions are the same for \(\kappa\) and \(\lambda\). We describe them for \(\kappa\).

\emph{\(\Gamma\) finite.} For \(x\in K^G\) let \(O(x)\) be the set of all \(g\in G\) with \(x(g)=1\) and \(x(g\gamma)=0\) for all \(\gamma\in\Gamma\setminus\{e\}\). Every coset \(g\Gamma\) contains at most one element of \(O(x)\), and each of its elements belongs to \(O(x)\) with the probability \(c\). For different cosets these events are independent. So the distribution \(\zeta\) of \(O(x)\) in the space \(Z\) of the subsets of \(G\) depends only on \(c\), and \(\kappa\) and \(\lambda\) give the same \(\zeta\). We have \(O(gx)=gO(x)\), and so \(G\) acts ergodically on \((Z,\zeta)\). It acts freely: let \(g\ne e\). There are elements \(h_1,h_2,\dots\) of \(G\) such that the sets \(h_i\Gamma\cup g^{-1}h_i\Gamma\) are disjoint. For \(i=1,2,\dots\) let \(F_i\) be the event that \(h_i\in O(x)\) and \(g^{-1}h_i\notin O(x)\). The events \(F_i\) are independent, and each one has at least the probability \(c-c^2>0\). So one of them occurs almost surely, and then \(gO(x)\ne O(x)\).

If \(O(x)=z\) is given, then the restrictions of \(x\) to the cosets \(g\Gamma\) are independent. On a coset that meets \(z\) the point \(x\) is determined by \(z\). On a coset \(g\Gamma\) that does not meet \(z\) the word \((x(g\gamma))_{\gamma\in\Gamma}\) has the distribution \(\kappa^\Gamma\) under the condition that it belongs to \(W\), where \(W\subseteq K^\Gamma\) is the set of all words except for those in which \(1\) occurs once and \(0\) at all other places. We denote this distribution by \(\kappa_W\). Let \(T\) be a subset of \(\{z\in Z:z\cap\Gamma=\emptyset\}\) that contains exactly one point of every orbit of \(\Gamma\) in this set, let \(\kappa_z=\kappa_W\) for \(z\in T\), and let \(\kappa_z\) be concentrated in one point for \(z\notin T\). If we assign to \(x\) the pair \((z,a)\) with \(z=O(x)\) and \(a(g^{-1}z)=(x(g\gamma))_{\gamma\in\Gamma}\) for \(g^{-1}z\in T\), then we get an isomorphism of \(K^G\) onto \(Z*K^\Gamma\) that commutes with the actions of \(G\). We have \(\zeta(T)=\frac1{|\Gamma|}(1-|\Gamma|c)\), and from
\[
|\Gamma|H(\kappa)=H(\kappa^\Gamma)=H(c,\dots,c,1-|\Gamma|c)+(1-|\Gamma|c)H(\kappa_W)
\]
we get that \(\int H(\kappa_z)\,d\zeta(z)=H(\kappa)-\frac1{|\Gamma|}H(c,\dots,c,1-|\Gamma|c)\). This number is the same for \(\lambda\), and the Bernoulli actions with bases \(K\) and \(L\) are isomorphic by Proposition~\ref{p:actions}.

\emph{\(\Gamma\) infinite.} Let \(t\) be a generator of \(\Gamma\). Now let \(O(x)\) be the set of all \(g\in G\) with \(x(g)=1\) and \(x(gt)=x(gt^2)=0\), that is, of the places where the word \(100\) begins. For different elements \(g,g'\in O(x)\) the sets \(\{g,gt,gt^2\}\) and \(\{g',g't,g't^2\}\) are disjoint. So the probability that a finite set \(S\subseteq G\) is contained in \(O(x)\) is \(c^{|S|}\) if the sets \(\{g,gt,gt^2\}\), \(g\in S\), are disjoint, and otherwise it is \(0\). Hence the distribution \(\zeta\) of \(O(x)\) depends only on \(c\). As before \(G\) acts ergodically and freely on \((Z,\zeta)\); here the sets \(\{h_i,h_it,h_it^2\}\cup\{g^{-1}h_i,g^{-1}h_it,g^{-1}h_it^2\}\) have to be disjoint. Almost surely the set \(\{j\in\ZZ:gt^j\in O(x)\}\) is unbounded in both directions for all \(g\in G\).

For \(z\in Z\) with \(e\in z\) let \(\tau(z)\ge3\) be the smallest \(j\ge1\) with \(t^j\in z\). If \(O(x)=z\) and \(g\in z\), then the word \(x(gt^3)x(gt^4)\cdots x(gt^{\tau-1})\), \(\tau=\tau(g^{-1}z)\), stands between two words \(100\), and it belongs to the set \(W_l\subseteq K^l\), \(l=\tau-3\), of the words that do not contain \(100\). If \(z\) is given, then these words are independent, and their distributions are the measures \(\kappa^l\) under the condition \(W_l\). For let \(j_0<j_1<\dots<j_r\) and \(w_i\in W_{l_i}\), \(l_i=j_i-j_{i-1}-3\ge0\). In the word
\[
100\,w_1\,100\,w_2\,100\cdots w_r\,100
\]
the word \(100\) begins only at the \(r+1\) places that are visible here. So the probability that this word stands at the places from \(gt^{j_0}\) to \(gt^{j_r+2}\) is at the same time the probability that \(gt^{j_0},\dots,gt^{j_r}\) are the elements of \(O(x)\) between the first and the last one of them, and that the words between them are \(w_1,\dots,w_r\); and it is equal to \(c^{r+1}\prod_i\kappa^{l_i}(\{w_i\})\). What stands outside of these places is independent of this, and for different cosets of \(\Gamma\) everything is independent.

So let \(A=\bigcup_{l\ge0}K^l\), let \(\kappa_z\) be the measure \(\kappa^{\tau(z)-3}\) under the condition \(W_{\tau(z)-3}\) if \(e\in z\), and let \(\kappa_z\) be concentrated in one point if \(e\notin z\). If we assign to \(x\) the pair \((z,a)\) with \(z=O(x)\) and \(a(g^{-1}z)=x(gt^3)\cdots x(gt^{\tau-1})\) for \(g\in z\), \(\tau=\tau(g^{-1}z)\), then we get an isomorphism of \(K^G\) onto \(Z*A\) that commutes with the actions of \(G\).

It remains to compute \(\int H(\kappa_z)\,d\zeta(z)\). We consider the probability under the condition that \(e\in O(x)\), an event of probability \(c\). Then \(x(t^3),x(t^4),\dots\) are independent with the distribution \(\kappa\), and \(\tau\) is the smallest \(j\ge3\) such that the word \(100\) stands at the places \(t^j,t^{j+1},t^{j+2}\). The mean of \(\tau\) is \(1/c\), by Kac's formula. The word \(x(t^3)\cdots x(t^{\tau+2})\) has \(\tau\) letters, and its probability is the product of the probabilities of its letters. By Wald's identity its entropy is the mean of \(\tau\) times \(H(\kappa)\), that is, \(H(\kappa)/c\). On the other hand this word is given by \(\tau\) and by the word between the two words \(100\), and so its entropy is the sum of the entropy \(H(\tau)\) of the distribution of \(\tau\) and of the mean \(\frac1c\int H(\kappa_z)\,d\zeta(z)\) of the entropies of the measures \(\kappa_z\) with \(e\in z\). Hence
\[
\int_ZH(\kappa_z)\,d\zeta(z)=H(\kappa)-c\,H(\tau)\,.
\]
The distribution of \(\tau\) is determined by \(\zeta\). So the number on the right is the same for \(\lambda\), and the Bernoulli actions with bases \(K\) and \(L\) are isomorphic by Proposition~\ref{p:actions}. This completes the proof of Theorem~\ref{thm:A}.

\subsection{Actions without a finite invariant measure}

Now let \(G\) be a countable group that acts freely on a standard space \(Z\) with a \(\sigma\)-finite measure \(\zeta\), such that null sets are carried to null sets and such that every invariant set or its complement is a null set. On \(Z\times K^G\) we use the measure \(\zeta\times\kappa^G\), and isomorphisms are defined as in Section~\ref{sec:intro}.

\begin{proposition}\label{p:infinite}
Suppose that no finite measure that is equivalent to \(\zeta\) is invariant under \(G\). Let \((K,\kappa)\) and \((L,\lambda)\) be standard probability spaces that do not consist of one atom. Then the diagonal actions of \(G\) on \(Z\times K^G\) and \(Z\times L^G\) are isomorphic by an isomorphism that is the identity on \(Z\).
\end{proposition}

\begin{proof}
There is a partition of \(Z\) into sets \(Z_1,Z_2,\dots\) with injective Borel maps \(\psi_i:Z\to Z_i\) onto \(Z_i\), up to null sets, such that \(\psi_i(z)\in Gz\) for all \(z\). For by a theorem of Hajian and Ito \cite{HaI69}, see \cite[Theorem~1.21]{Tse15}, there are a set \(W\) with \(\zeta(W)>0\) and elements \(g_1,g_2,\dots\) of \(G\) such that the sets \(g_iW\) are disjoint. For an infinite set \(J=\{i_1<i_2<\cdots\}\) of numbers let \(Y_J=\bigcup_{i\in J}g_iW\). Up to a null set \(Z\) is the union of disjoint sets \(E_k\subseteq h_kW\), \(k\ge1\), with \(h_k\in G\). The maps \(z\mapsto g_{i_k}h_k^{-1}z\), \(z\in E_k\), form an injective map of \(Z\) into \(Y_J\), and it carries every point to a point of its orbit. So by the argument of Schr\"oder and Bernstein there is such a map of \(Z\) onto every set that contains \(Y_J\). We take disjoint infinite sets \(J_1,J_2,\dots\) and put \(Z_i=Y_{J_i}\) for \(i\ge2\) and \(Z_1=Z\setminus\bigcup_{i\ge2}Z_i\).

As in the proof of \cite[Proposition~3.2]{BHI18} the map \((z,x)\mapsto(z,a)\) with \(a(g^{-1}z)=x(g)\) is an isomorphism of \(Z\times K^G\) onto the space \(Z*K\) of the pairs \((z,a)\), \(a\in K^{Gz}\), on which \(G\) acts by \(g(z,a)=(gz,a)\). To \((z,a)\) we assign \((z,a')\) with \(a'(w)=(a(\psi_i(w)))_{i\ge1}\) for \(w\in Gz\). Since every point of \(Gz\) is of the form \(\psi_i(w)\) for exactly one pair \((i,w)\), this is an isomorphism of \(Z*K\) onto \(Z*K^{\NN}\) with the measure \(\kappa^\NN\) on \(K^\NN\), and it commutes with \(G\). The measure \(\kappa^\NN\) has no atoms. So \((K^\NN,\kappa^\NN)\) and \((L^\NN,\lambda^\NN)\) are isomorphic, and \(Z*K\cong Z*K^\NN\cong Z*L^\NN\cong Z*L\).
\end{proof}

For transformations that preserve an infinite measure this is due to Meyerovitch \cite{Mey11}.

\end{document}